\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{020}
\newcommand{\PLversion}{2.0.4}
\usepackage{booktabs}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Two-Coset and One-Overlap Obstructions for Dihedral Difference Bases},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Two obstructions to small dihedral difference bases from cyclic fibres, convolution and the count of unordered pairs.},
  pdfkeywords={difference basis, dihedral group, one-overlap factorization, cyclic convolution, Lean, MSC 05B10, 20D60}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\pos}[1]{\left[#1\right]_+}
\title{Two-Coset and One-Overlap Obstructions\\for Dihedral Difference Bases}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}

\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
A difference basis in a finite group is a set whose quotients cover the group.
In the dihedral group with $p^2$ rotations, for prime $p\ge7$, a difference
basis of size $2p+1$ cannot have either component's exponents in exactly two
classes modulo $p$. At $p=5$, explicit size-eleven bases realize that condition
on each side. We also consider splits with exactly one surplus mixed
representation. Projection modulo $p$ gives a cyclic convolution equation,
and pairing ordered same-type representations gives a separate bound on
each rotation fibre. These conditions exclude the splits $5+10$, $10+17$
and $26+37$ at $p=7,13,31$, respectively, in both orientations.
At $p=3$, both orientations of $2+5$ occur.
\end{abstract}
\PLsubjects{difference basis, dihedral group, one-overlap factorization, cyclic convolution, Lean}{05B10, 20D60}

\section{Two restrictions at size \texorpdfstring{$2p+1$}{2p+1}}
Number the vertices of a regular $49$-gon from $0$ to $48$. Consider
the rotations by $0,7,14,\ldots,42$ steps. These seven
rotations, together with eight suitably chosen reflections, suffice to
express every symmetry by undoing one chosen motion and then applying
another. All seven rotation exponents have the same remainder modulo $7$.
Could an equally small dictionary instead use rotations in exactly two
remainder classes? We show that this fails at seven and at every larger
prime, even when the two classes have very different sizes.

Write $D_{2n}$ for the dihedral group with $n$ rotations. A difference basis
is a subset $S$ such that every group element has the form $xy^{-1}$ with
$x,y\in S$. Banakh and Gavrylkiv's count of mixed pairs gives the lower
bound $2\sqrt n$ \cite[Corollary~3]{BG}. For square rotation order $p^2$
with $p$ an odd prime, Problem 007 raised the bound to $2p+1$ and gave
the $49$-gon example above \cite{PL7}. At $p=11$, Problem 014 excludes
an intact subgroup coset as the rotation component and gives progression
bounds for both components \cite{PL14}.

\begin{theorem}\label{thm:main}
Let $p\ge7$ be prime and let $S\subseteq D_{2p^2}$ be a difference basis
of size $2p+1$. Neither its rotation exponents nor its reflection exponents
meet exactly two cosets of $p\Z/p^2\Z$.
\end{theorem}

\begin{theorem}\label{thm:five}
In $D_{50}$ there is an eleven-element difference basis whose rotation
exponents meet exactly two cosets of $5\Z/25\Z$. There is also one whose
reflection exponents meet exactly two cosets.
\end{theorem}

\begin{theorem}\label{thm:overlap}
In $D_{2p^2}$ with $p=7,13,31$, there is no difference basis whose
rotation and reflection cardinalities, in either order, are $5,10$,
$10,17$, and $26,37$, respectively.
\end{theorem}

\begin{theorem}\label{thm:three}
In $D_{18}$ there are seven-element difference bases with two rotations
and five reflections, and with five rotations and two reflections.
\end{theorem}

Theorem~\ref{thm:main} applies to every split between rotations and
reflections. The mixed-pair count at $p=7$ permits component sizes
$5,6,7,8,9,10$ before the coset restriction is applied. At size $2p+1$,
write the smaller component size as $p-s$. The larger is $p+s+1$ and
their product is $p^2+p-s(s+1)$. Given mixed coverage, there is exactly
one surplus representation if and only if $p=s(s+1)+1$, with those two
unordered sizes. At $p=7$ this gives $5+10$.
The known $7+8$ basis at $p=7$ remains possible. At $p=11,13,31$, the
unrestricted attainment of $2p+1$ is unresolved in this work.

\section{Reduction to cyclic covering}\label{sec:reduction}
Use the presentation $r^n=s^2=1$, $srs=r^{-1}$, with rotations $r^x$
and reflections $sr^y$. On $\Z/n\Z$, these act as $z\mapsto z+x$
and $z\mapsto-z-y$, respectively. If $P,Q$ are the respective physical
exponent sets, the mixed quotients have reflection exponents $Q-P$.
The rotation exponents obtained from same-type quotients form
$(P-P)\cup(Q-Q)$. Thus with $R=\Z/p^2\Z$, the sets $A=-P$, $B=Q$
satisfy exactly the covering requirements
\begin{equation}\label{eq:cover}
  A+B=R,\qquad (A-A)\cup(B-B)=R.
\end{equation}
These requirements allow interchanging the two sets, translating them
independently, and multiplying both by a common unit of $R$.

Let $q:R\to\F_p$ be reduction modulo $p$ and put $H=q^{-1}(0)$.
Choose the two-coset set as $A$. By translation and multiplication by a
unit, its two occupied residues may be taken to be $0$ and $1$, with the
larger fibre at $0$. Write $A_i=A\cap q^{-1}(i)$, $u=\card{A_0}$,
$v=\card{A_1}$, $a=u+v$ and $b_j=\card{B\cap q^{-1}(j)}$. Put
$b=\sum_j b_j$. Here $1\le v\le u\le p$ and $a+b=2p+1$.
Every mixed sum in residue $j$ uses a point from $A_0$ and the $j$-fibre
of $B$, or a point from $A_1$ and the $(j-1)$-fibre of $B$. Since each
residue class of $R$ contains $p$ points, we obtain
\begin{equation}\label{eq:capacity}
  ab\ge p^2,\qquad u b_j+v b_{j-1}\ge p \quad(j\in\F_p).
\end{equation}
Also $q(A-A)\subseteq\{0,1,-1\}$. Hence every one of the $p$ points
in $q^{-1}(2)$ must come from $B-B$.

\section{The possible fibre counts}\label{sec:profiles}
The local bounds in \eqref{eq:capacity} charge a missing fibre
to its neighbours. The product bound limits the total size available
to pay for these gaps. Together they force $a,b$ to be $p,p+1$ in
some order. In either case all fibres of $B$ are occupied.

\paragraph{When $a<p$.}
If $b_j=0$, then $b_{j-1}\ge3$ because $2v\le a<p$. If $b_j=1$,
then $b_{j-1}\ge2$ because $u+v<p$. Both facts give
\[
  \pos{3-2b_j}\le \pos{2b_{j-1}-3},
  \qquad [x]_+=\max(x,0).
\]
Summing over the cyclic indices gives $2b\ge3p$. Write $a=p-r$
with $r\ge1$, so $b=p+1+r$. The product inequality yields
$r(r+1)\le p$, while the summed inequality yields $p\le2r+2$.
Together these give $r\le2$ and $p\le6$, which excludes this case.

\paragraph{When $a\ge p$.}
Write $z$ for the number of empty fibres, and $E=\sum_j\pos{b_j-1}$
for the number of points above one per occupied fibre. Thus $E=b-p+z$.
We have $v<p$, since $v=p$ would force $u=p$, $b=1$ and $ab=2p<p^2$.
Each empty fibre has a predecessor of size at least two, so $z\le E$ and
$b\ge p$. If $2v<p$, each such predecessor has size at least three,
so in that case $2z\le E$. An empty fibre also has a successor of size
at least two whenever $u<p$.

If $a=p$, then $u,v<p$ and $2v<p$ because $p$ is odd. Since
$b=p+1$, the inequality $2z\le E=z+1$ gives $z\le1$. An empty
fibre would require a predecessor of size at least three and a successor
of size at least two. These are different fibres and contribute at least
three to $E$, contradicting $E=z+1=2$. Thus $B$ has a unique double
fibre, with all other fibres singletons.

If $a=p+1$, then $b=p$ and $E=z$. For $2v<p$ this already
forces $z=0$. Otherwise $u<p$, since $u=p$ would give $v=1$.
Now each empty fibre has both a predecessor and a successor of size at
least two.

\newpage
The two pointwise bounds
\[
  \mathbf 1_{b_j=0}\le\pos{b_{j-1}-1},\qquad
  \mathbf 1_{b_j=0}\le\pos{b_{j+1}-1}
\]
are equalities at every index because both sides sum to $z=E$. Combining
them gives $\mathbf 1_{b_{j+2}=0}=\mathbf 1_{b_j=0}$. Addition by $2$
cycles through all of $\F_p$ because $p$ is odd. An empty fibre would
therefore make all fibres empty, contradicting $b=p$. This leaves one
point in each fibre of $B$.

At $p=7$, this calculation eliminates $a=5,6$ because they require
$b\ge11$, and $a=9,10$ because they require $b\ge7$. It leaves $a=7$
with one double fibre or $a=8$ with all fibres singletons.

\section{The differences in residue two}\label{sec:differences}
Write $w_j$ for one selected point of $B$ in residue $j$.

\paragraph{One point in every fibre.}
All ordered differences of residue $2$ are $w_j-w_{j-2}$. Their sum is
$0$ in $R$ because $j\mapsto j-2$ permutes the indices. If they cover
$q^{-1}(2)$, each point of that fibre occurs once, and their sum would
instead be
\[
  \sum_{k=0}^{p-1}(2+kp)=2p+p^2(p-1)/2=2p\ne0\quad\text{in }R.
\]
This is Hoffman's transversal obstruction \cite[\S5]{Hoffman}, here used
in the residue forced by the presence of two occupied cosets of $A$.

\paragraph{One double fibre.}
Let $t$ denote the double residue and $e$ the extra point there. Whenever
$j,j-1$ are both singleton residues, the mixed sums in residue $j$ are
exactly $A_0+w_j$ and $A_1+w_{j-1}$. Together they cover the fibre and
their sizes sum to $p$, so they are disjoint. Subtracting $w_j$ from this
partition gives
\begin{equation}\label{eq:translate}
  A_1-d_j=H\setminus A_0,\qquad d_j=w_j-w_{j-1}.
\end{equation}
The sum of the points of $A_1-d_j$ is $\sum_{x\in A_1}x-vd_j$.
It is independent of $j$ by \eqref{eq:translate}. Since $0<v<p$,
the scalar $v$ is invertible modulo $p^2$. Hence all such $d_j$ are equal,
say to $d$.

For the selected representatives, the differences in residue $2$ are
$w_j-w_{j-2}$. For $j\notin\{t,t+1,t+2\}$, both increments in this
difference are the common $d$, giving the one value $2d$. The three
exceptional endpoints give at most three more values. The extra point
$e$ can appear only as $e-w_{t-2}$ or $w_{t+2}-e$ in residue $2$.
Consequently the fibre contains at most six realized differences, fewer
than $p$ for $p\ge7$. Figure~\ref{fig:double} shows the count at the first
excluded prime. This finishes Theorem~\ref{thm:main}.

\begin{figure}[!htb]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(447,96)
\PLat{44}{82}{Start}
\PLat{44}{47}{End}
\PLat{44}{19}{Difference}
\PLbar{91}{6}{146}{88}{ice}
\PLat{115}{82}{$w_5$}\PLat{115}{47}{$w_0$}
\put(115,73){\PLpaint{hot}{\vector(0,-1){17}}}
\PLat{115}{19}{\PLpaint{hot}{$w_0-w_5$}}
\PLat{164}{82}{$w_6$}\PLat{164}{47}{$w_1$}
\put(164,73){\PLpaint{hot}{\vector(0,-1){17}}}
\PLat{164}{19}{\PLpaint{hot}{$w_1-w_6$}}
\PLat{213}{82}{$w_0$}\PLat{213}{47}{$w_2$}
\put(213,73){\PLpaint{hot}{\vector(0,-1){17}}}
\PLat{213}{19}{\PLpaint{hot}{$w_2-w_0$}}
\PLat{262}{82}{$w_1$}\PLat{262}{47}{$w_3$}
\put(262,73){\PLpaint{sea}{\vector(0,-1){17}}}
\PLat{262}{19}{\PLpaint{sea}{$2d$}}
\PLat{311}{82}{$w_2$}\PLat{311}{47}{$w_4$}
\put(311,73){\PLpaint{sea}{\vector(0,-1){17}}}
\PLat{311}{19}{\PLpaint{sea}{$2d$}}
\PLat{360}{82}{$w_3$}\PLat{360}{47}{$w_5$}
\put(360,73){\PLpaint{sea}{\vector(0,-1){17}}}
\PLat{360}{19}{\PLpaint{sea}{$2d$}}
\PLat{409}{82}{$w_4$}\PLat{409}{47}{$w_6$}
\put(409,73){\PLpaint{sea}{\vector(0,-1){17}}}
\PLat{409}{19}{\PLpaint{sea}{$2d$}}
\end{picture}
\figtitle{fig:double}{A double fibre at \(t=0\), with \(p=7\).
Read down each column. Four differences coincide and the shaded columns
give at most three more values. Replacing \(w_0\) by the extra point
adds at most \(e-w_5\) and \(w_2-e\), for at most six values in all.}
\end{figure}

\section{The endpoint at five}\label{sec:five}
Table~\ref{tab:exp} gives the physical exponent sets for $D_{50}$ in the convention
of Section~\ref{sec:reduction}.
\[
\begin{array}{ccll}
\toprule
\text{Two-coset side} & & P\text{ for }r^x & Q\text{ for }sr^y \\
\midrule
\text{Rotations}  && 0,10,14,20,24 & 0,4,5,6,13,22 \\
\text{Reflections}&& 0,3,12,19,20,21 & 0,1,5,11,15 \\
\bottomrule
\end{array}
\]
\datatitle{tab:exp}{Rotation and reflection exponents of the two bases at order \(50\).}
Both bases have eleven elements and their designated exponent sets have two
occupied residues. For the first pair, $A=-P=\{0,1,5,11,15\}$ and
$B=Q$. Take the union of the two columns in each row of
Table~\ref{tab:rows} to get the five mixed sums in that residue class.
The doubled fibre $B_0=\{0,5\}$ enters the first column at $j=0$ and the
second at $j=1$. The columns intersect in $\{5,15\}$ and $\{6,11\}$,
respectively. At $j=2$ the columns are disjoint and their union is
$\{2,7,12,17,22\}$.

\begin{table}[ht]
\centering
\begin{tabular}{rll}
\toprule
Residue $j$ & $A_0+B_j$ & $A_1+B_{j-1}$ \\
\midrule
$0$ & $0,5,10,15,20$ & $5,15$ \\
$1$ & $6,11,21$ & $1,6,11,16$ \\
$2$ & $2,12,22$ & $7,17$ \\
$3$ & $3,13,18$ & $8,23$ \\
$4$ & $4,9,19$ & $14,24$ \\
\bottomrule
\end{tabular}
\datatitle{tab:rows}{The two contributions to the mixed sums modulo $25$ for the
rotation-side witness. Their union in each row is the full residue fibre.
Here $B_j=B\cap q^{-1}(j)$.}
\end{table}

Rotations in residue $2$ come from $B-B$, since $A-A$ has residues only
$0,1,-1$. The differences $6-4$, $4-22$, $0-13$, $5-13$ and $22-0$
give $2,7,12,17,22$ modulo $25$. This is the same fibre as in
Section~\ref{sec:differences}, and at $p=5$ all its values are attained.
For each displayed witness, the full quotient check gives five distinct
mixed sums and five distinct same-type differences in every residue class
modulo $5$. Equivalently, the quotients include all fifty
permutations of the form $z\mapsto z+x$ or $z\mapsto -z-y$ on
$\Z/25\Z$. Both checks are reproducible from the printed exponent lists.
The general odd-prime lower bound \cite{PL7} makes the examples sharp.
The value $11$ for $D_{50}$ was already tabulated by Banakh and Gavrylkiv
\cite[Table~2]{BG}.

\section{One overlap and the rotation bound}\label{sec:overlap}

For the splits in Theorem~\ref{thm:overlap}, the sizes $a=\card{A}$ and
$b=\card{B}$ satisfy both $a+b=2p+1$ and $ab=p^2+1$. We may put the
smaller set first, since \eqref{eq:cover} is symmetric in $A,B$.
Temporarily write $A,B$ also for their indicator functions, use $*$ for
cyclic convolution, and write $\mathbf 1$ for the all-ones function on
the group in use. The mixed condition in \eqref{eq:cover} says one sum
is represented twice and the others once. Translate one set to put the
doubled sum at zero, so that $A*B=\mathbf 1+\delta_0$.

The sets can also be made centrally symmetric, with the double still at
zero. This is the one-overlap symmetry of Shinohara
\cite{Shinohara,SS}, also a special case of
Kreher, Li and Stinson \cite[Theorem~3.22 and Corollary~3.24]{KLS}.
Here is the group-ring calculation used in the reduction. Write
$A^-(x)=A(-x)$ and $F=A^-*B-\mathbf 1$. Then $F*F^-=\delta_0$
by commutativity, $A*B=\mathbf 1+\delta_0$, and
$\mathbf 1*T=(\sum T)\mathbf 1$. The coefficient at zero is $\sum_xF(x)^2=1$,
and $\sum_x F(x)=1$, so $F=\delta_c$ for some $c$.
Convolving $A^-*B=\delta_c*A*B$ with $A$ gives $A^-=\delta_c*A$,
and inversion of the original mixed identity gives $B^-=\delta_{-c}*B$
by the same cancellation. Translating by $c/2$ and $-c/2$ makes both sets
symmetric. The translations preserve internal differences, and the two
translation amounts sum to zero.

Let $\alpha_i=\card{A\cap q^{-1}(i)}$ and $\beta_i=\card{B\cap q^{-1}(i)}$.
Projection to $C_p=\Z/p\Z$ now gives
\begin{equation}\label{eq:convolution}
  \alpha*\beta=p\mathbf 1+\delta_0,
  \qquad \alpha_i=\alpha_{-i},\quad \beta_i=\beta_{-i},
  \qquad \sum_i\alpha_i=a,\quad\sum_i\beta_i=b .
\end{equation}
Each coefficient is in $[0,p]$. Only the origin of $\Z/p^2\Z$ is fixed by
negation, so the center entries satisfy $\alpha_0\equiv a$ and
$\beta_0\equiv b\pmod 2$.

For the rotations, symmetry makes same-type differences equivalent to
same-type sums. An unordered pair with repetition contributes two
ordered pairs if its entries are distinct and one if they are equal.
Write
\[
  R_j=(\alpha*\alpha)_j+(\beta*\beta)_j,
  \qquad D_j=\alpha_{j/2}+\beta_{j/2}.
\]
Here $j/2$ is taken in $C_p$. The number of unordered same-type pairs
with sum in residue $j$, counting the two components separately, is
$(R_j+D_j)/2$. If $j\ne0$, full coverage of the fibre needs at least $p$
such pairs. In the zero fibre there are already $(a+b+1)/2$ pairs summing
to zero in $\Z/p^2\Z$. Indeed every nonzero element pairs with its negative
and exactly one of the two sets contains zero, since $a+b=2p+1$ is odd.
The other $p-1$ targets need one pair each. Consequently
\begin{equation}\label{eq:parity}
 R_j+D_j\ \ge\
 \begin{cases}
 2p,& j\ne0,\\
 2(p-1)+a+b+1=4p,& j=0.
 \end{cases}
\end{equation}

\paragraph{A worked failure at $p=7$.}
In $C_{49}$ take $A=\{-2,-1,0,1,2\}$ and
$B=\{2+5k:0\le k\le9\}$. Both sets are symmetric modulo $49$.
Their integer mixed sums enumerate $0,1,\ldots,49$ once each, so every
reflection exponent is covered. In residue order $0,1,\ldots,6$ their profiles are
\[
 \alpha=(1,1,1,0,0,1,1),\qquad \beta=(2,1,2,1,1,2,1),
 \qquad \alpha*\beta=(8,7,7,7,7,7,7).
\]
The residue-zero ordered count is $R_0=\sum_i(\alpha_i^2+\beta_i^2)=21$.
Subtracting the $15$ pairs summing to the physical zero leaves six
ordered pairs for six nonzero targets, so the ordinary count passes.
Since $D_0=1+2=3$, there are $(21+3)/2=12$ unordered pairs.
Of these, $(15+1)/2=8$ sum to zero, leaving only four pairs for the
six nonzero multiples of seven.
The shortfall is \(4<6\), even though the ordered count was sufficient.
The actual same-type differences in this fibre are $\{0,14,35\}$.

\section{Exhausting the quotient profiles}\label{sec:search}

Write $p=2h+1$. A common unit dilation permutes residue fibres and
preserves \eqref{eq:convolution} and \eqref{eq:parity}. If a nonzero
residue has a largest off-center entry of $\alpha$, dilate that residue
to $1$. This is possible because every nonzero residue lifts to a unit
modulo $p^2$. With $t=\sum_{i=1}^h\alpha_i$, enumerate
\[
  \alpha_0=a-2t,\qquad \alpha_1=m,\qquad
  0\le\alpha_i\le m\ (2\le i\le h),\qquad
  \sum_{i=2}^h\alpha_i=t-m
\]
over $0\le t\le\lfloor a/2\rfloor$ and $0\le m\le t$.
The $m=0$ branch includes profiles supported only at zero. Several
dilations can give the same profile or different profiles with a tied
maximum. The argument requires at least one representative of each
possible pair.

For each first profile, a modular computation forces the entire second
profile. Set $L=p+1$, $M=L^p-1$, and
$E(\gamma)=\sum_{i=0}^{p-1}\gamma_iL^i$. Evaluation respects cyclic
convolution modulo $M$, because $L^p\equiv1\pmod M$. This is the
evaluation step in cyclic Kronecker substitution \cite[\S2.6]{HHL}.
The constant
profile with entry $p$ evaluates to $M$. Thus \eqref{eq:convolution}
implies $E(\alpha)E(\beta)\equiv1\pmod M$.

Since the entries are
base-$L$ digits and $0<b<p^2$, a possible $E(\beta)$ is strictly below
$M$ and its digits must be those of the unique modular inverse.
The implication is sufficient for rejection. A profile that can be
realized by a basis must have this inverse with symmetric digits, mass
$b$ and all inequalities \eqref{eq:parity}.

For instance, the profiles at \(p=7\) in Section~\ref{sec:overlap}
give \(294985\cdot332426\equiv1\pmod{2097151}\).
The following direct calculation produces the columns of
Table~\ref{tab:profiles} before any dilation or batching.

\begin{center}
\setlength{\fboxsep}{7pt}
\fbox{\begin{minipage}{.92\linewidth}\small
\textbf{Counting labelled profiles.}
For each nonnegative integer \(h\)-tuple \(u\) with \(2\sum u_i\le a\),
count \(\alpha=(a-2\sum u_i,u,u^{\rm rev})\) once, where \(u^{\rm rev}\)
reverses \(u\). Stop at the first failed test for this \(\alpha\).
\smallskip

\noindent\textbf{1.} Invert \(E(\alpha)\) modulo \(M\), skipping nonunits.
Read the least nonnegative inverse in \(p\) base-\(L\) digits, low digit
first, padding with zeros, to obtain \(\beta\).\par
\noindent\textbf{2.} Check symmetry, mass and the integer convolution
in \eqref{eq:convolution} to exclude carries. Count an exact mixed pair.\par
\noindent\textbf{3.} Require \(R_j\ge p+(a+b-1)[j=0]\) for every \(j\),
where brackets denote the indicator. Count an ordered survivor.\par
\noindent\textbf{4.} Count a parity survivor if \eqref{eq:parity} holds for every \(j\).
\end{minipage}}
\end{center}

The certificate splits the enumeration by $t,m$ and then by successive
digits of the bounded suffix. A branch with remaining mass greater than
the number of remaining positions times their cap is empty. For each
remaining block the checker reconstructs the words. It may skip a word
only when a supplied divisor greater than one divides both the word and
$M$. It checks one modular inverse for the product of the unskipped words,
and uses prefix and suffix products to recover each inverse individually.
It rejects the block if a word has an inverse passing the digit, mass
and parity tests. The checked branch and arithmetic implications give
the rejection at the level of physical dihedral bases.

Table~\ref{tab:profiles} reports the tally before normalization.
For example the $p=31$ row begins with the weak compositions of $13$ into
the $15$ antipodal counts and the unused pair count contributing to
$\alpha_0$, giving $\binom{28}{13}$. After dilation fix \(\alpha_1=m\).
The remaining fourteen entries are at most \(m\) and sum to at most \(13-m\).
Counting these tuples for \(0\le m\le13\) gives the \(3{,}703{,}964\)
profiles used in the proof, with ties allowed. Two independent conventional
calculations give the same counts. The Lean rejection can use the
weaker modular inverse condition directly.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\toprule
$p$ & $(a,b)$ & First profiles & Exact mixed & Ordered count & Parity bound \\
\midrule
$3$  & $(2,5)$   & 2          & 1     & 1     & 1 \\
$7$  & $(5,10)$  & 10         & 3     & 3     & 0 \\
$13$ & $(10,17)$ & 462        & 39    & 30    & 0 \\
$31$ & $(26,37)$ & 37,442,160 & 1,305 & 1,050 & 0 \\
\bottomrule
\end{tabular}
\datatitle{tab:profiles}{Labelled centered first profiles and surviving pairs. After the
integer mixed equation, the ordered test removes the physical zero pairs
and requires one pair per other target. The last column applies \eqref{eq:parity}.}
\end{table}

\paragraph{The positive control at $p=3$.}
In $C_9$ take $A=\{0,1\}$ and $B=\{0,2,4,6,8\}$.
The mixed sums enumerate $0$ through $9$ before reduction. The differences
in $B$ include $2k$ for $-4\le k\le4$, covering $C_9$. Under
\eqref{eq:cover}, taking the physical exponent sets $(P,Q)=(-A,B)$ or
$(-B,A)$ gives Theorem~\ref{thm:three}. The lower bound in
\cite{PL7} makes the size sharp. The minimum for $D_{18}$ was already
tabulated in \cite[Table~2]{BG}.

\section*{Related work}
The mixed condition alone is a cyclic one-overlap factorization, or a
positive thin Lehman pair of circulant matrices \cite[\S1.3]{SS}.
Kreher, Li and Stinson give the equivalent binary two-level
cross-correlation condition \cite[Lemma~4.12]{KLS}. A standard
interval-and-progression construction supplies mixed coverage for each
split \cite[Lemma~4.1]{KLS}. Same-type rotation coverage adds a separate
condition on the two internal difference sets.

Sakuma and Shinohara classify all cyclic one-overlap pairs with smaller
factor size at most eight as degenerate British number system (DBNS) pairs
\cite[Theorem~4.10]{SS}. At $p=7$, the classification already implies
the physical exclusion. Their alternating radix form has equally many
radices on each side, all at least two. Since those on one side multiply
to the prime $5$, each side has just one digit. Both factors are
therefore progressions. Their two
internal difference sets together contain at most $9+19-1=27$ values,
short of $49$. Translations, inversion of either factor, and common
unit dilation preserve the size of the union. The $p=13,31$ exclusions
use the quotient constraints without a DBNS assumption. The small-order
classification of Kreher, Li and Stinson covers abelian group orders
at most $34$ \cite[\S4]{KLSComp}, outside the underlying cyclic orders
$49$, $169$ and $961$ in Theorem~\ref{thm:overlap}.

\section*{Concluding remarks}

The two restrictions test different parts of a proposed basis.
At \(p=7\) two occupied cosets leave too few values in one rotation
fibre. In the \(5+10\) example the mixed sums cover every reflection,
yet counting unordered pairs exposes a rotation deficit that ordered
counts miss. Neither restriction excludes the \(7+8\) example of Problem 007.

\section*{Verification}

Lean 4.36.0 checks the two-coset exclusion for actual rotations and
reflections, both order-$50$ witnesses, and both orientations of the
order-$18$ example. The one-overlap formalization connects the physical
quotient condition to centering, projection, the parity bound, the
normalized word domain and the modular inverse tests.
Lean checks the physical exclusions in Theorem~\ref{thm:overlap} in both
orientations. For $p=31$, 64 kernel-checked modules cover all $3{,}703{,}964$
normalized first profiles. The physical exclusion uses only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In the \href{https://github.com/troytsv/project-lemma/tree/dihedral-two-coset-obstruction-v2.0.4/problems/020-dihedral-two-coset-obstruction}{tagged source}, \texttt{checks/check\_one\_overlap.py}
covers the small cases. The labelled count at \(31\) is implemented in
\texttt{checks/direct31.c}. The
\href{https://github.com/troytsv/project-lemma/releases/tag/dihedral-two-coset-obstruction-v1.0.0}{original edition}
contains the two-coset result, whose historical priority remains undetermined.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/dihedral-two-coset-obstruction-v2.0.4}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and set its scope. AI systems in OpenAI Codex reviewed prior work, developed the arguments, ran the computational checks, wrote the Lean formalization and drafted the paper.

\clearpage
\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}